\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Sharp gap-dependent Chern certification from a fixed grid of projectors},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Sharp gap-dependent Chern certification from a fixed grid of projectors}
\ifdefined\AnonymousReview
  \author{Anonymous}
  \hypersetup{pdfauthor={}}
\else
  \author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
    \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
    \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
  \hypersetup{pdfauthor={Lin Tao}}
\fi
\date{19 December 2026}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
We study whether lower-band projectors on a fixed \(16\times16\) Brillouin-zone grid identify the continuum Chern number of a two-band Hamiltonian. Each component of the Bloch vector has coordinate Fourier degree at most one, including diagonal hops, and the Bloch radius lies in \([\gamma,1]\) throughout the torus. As the lower radius bound \(\gamma\) tends to zero, the minimum grid separation between different Chern sectors in operator norm is \(\Theta(\gamma^{7/4})\). The lower estimate uses sampling of the cross product together with sign-sensitive interpolation along two coordinate circles. A pair of admissible trigonometric-polynomial Hamiltonians with different continuum degrees attains the exponent. Only projectors are measured; the gap and range assumptions are independent promises. The exponent sets the worst-case deterministic precision required for identification.
\end{abstract}

\noindent\textbf{Keywords:} Chern number, Bloch projector, finite sampling,
band gap, two-band Hamiltonian
\section{Definitions and observation
model}\label{definitions-and-observation-model}

Work on the oriented torus of period \(2\pi\) in each coordinate. The
grid is a translate of the product grid of spacing \(2\pi/16\). Write \[
 H=h\cdot\sigma,\quad h:T^2\to\mathbb R^3,\quad
 \operatorname{supp}\widehat h\subset\{-1,0,1\}^2,\quad
 \gamma\le |h|\le1,\quad n=h/|h|,\quad P=(I-n\cdot\sigma)/2.
\] The spectral splitting is \(2|h|\). Use
\(C=(2\pi i)^{-1}\int\mathrm{tr}(P[\partial_xP,\partial_yP])\,dx\,dy=-\deg n\),
by the Pauli product identity. Reversing convention changes no
separation. Put \[
 \delta=\max_G\|P_1-P_2\|_{op}=\tfrac12\max_G|n_1-n_2|,
 \qquad d_\gamma=\inf_{C_1\ne C_2}\delta .
\] If the two unit fields are nowhere antipodal, their normalized
straight interpolation gives a homotopy. Hence distinct Chern numbers
force an antipodal point.

\medskip
\noindent\textbf{Theorem.}
There exist constants \(c,C_*,\gamma_*>0\), independent of the grid
translation, such that \(c\gamma^{7/4}\le d_\gamma\le C_*\gamma^{7/4}\)
for \(0<\gamma\le\gamma_*\). The lower bound holds throughout
\(0<\gamma\le1\) for every pair of admissible models with distinct Chern
numbers.

\section{Lower bound}\label{lower-bound}

Rescale each vector separately by its own global maximum so both maxima
equal one. This preserves the data and can only improve the lower
radius. Write \(F=h_1\times h_2\), \(D=h_1\cdot h_2\). The 25 possible
Fourier coefficients of F are exactly recovered from its hypothetical
grid values by discrete orthogonality. Each has norm at most
\(2\delta\), since this bounds F on the grid. Thus \[
 \|F\|_\infty\le50\delta,\qquad
 \|\partial_j F\|_\infty\le100\delta .
 \tag{1}
\] This is a comparison of feasible models, requiring no experimental
access to F. At every zero z of D, \[
              |h_i(z)|\le |F(z)|/\gamma \quad(i=1,2).
 \tag{2}
\] The uniform bound alone gives a sufficient error scale of order
\(\gamma^2\). We exploit the derivative bound at an antipode and the
separate degree-one restrictions to improve it.

\subsection{Circle interpolation and sign
changes}\label{circle-interpolation-and-sign-changes}

Write \(s(a,b)=|\sin((a-b)/2)|\), and let \(\ell\) denote shortest
angular distance. Then \(\ell/\pi\le s\le\ell/2\). For a vector
trigonometric polynomial v of degree at most one and three distinct
nodes a,b,c, the coefficient multiplying v(a) in the interpolation
formula at t is \[
 L_a(t)=\frac{\sin((t-b)/2)\sin((t-c)/2)}
 {\sin((a-b)/2)\sin((a-c)/2)}.
\] Use cyclic permutations for the remaining terms. These are cardinal
functions in the three-dimensional scalar space by the product-to-sum
identity. The formula also works for vectors of functions with the
supremum norm.

At five nodes of pairwise s-distance at least b, each nonzero v has at
most two values smaller in norm than \((b^2/4)\|v\|_\infty\). Otherwise
interpolation at three small nodes gives at most three quarters of its
supremum. Consequently two such polynomials have a common good node. On
any five grid nodes of one coordinate use \[
                    B=\sin^2(\pi/16)/4.
\] Also \(\|v'\|_\infty\le2\|v\|_\infty\) by bounding its two
nonconstant Fourier coefficients.

On a coordinate circle suppose D has opposite strict signs at p and q.
Pick zeros \(z_1,z_2\), one inside each arc between p and q. Set \[
 u_j=s(p,z_j),\quad v_j=s(q,z_j),\quad w=s(z_1,z_2).
\] Each arc between the zeros contains one of p,q. In particular if the
shorter arc contains p then \(u_1+u_2\le\pi w/2\), and if it contains q
the analogous estimate holds for the v's. Interpolate at \(q,z_1,z_2\)
to obtain \[
 h_i(p)=L_q(p)h_i(q)+e_i,\quad
 |L_q(p)|=\frac{u_1u_2}{v_1v_2},\quad
 |e_i|\le\frac{u_2|h_i(z_1)|}{v_1w}
           +\frac{u_1|h_i(z_2)|}{v_2w}.
 \tag{3}
\] The scalar coefficient, including its sign, is common to the two
fields.

\subsection{First circle --- from the antipode to a grid
column}\label{first-circle-from-the-antipode-to-a-grid-column}

Let \(r=\gamma^{1/4}\), assume \(0<r\le1\) and \(\delta<c r^7\) for a
sufficiently small absolute c.~Suppose there is an antipode
\((x_0,y_0)\). There F vanishes. Throughout the square of angular
half-width r about it, (1) gives \(|F|\le200c\gamma^2\). Take
\(200c<1/4\). Then D is negative on the square by connectivity, and the
normalized dot product there is below \(-\sqrt{15}/4\).

Choose five y nodes \(y_0+jr/4\), \(-2\le j\le2\). Apply the five-node
statement to \(y\mapsto h_i(\cdot,y)\) with \(b=r/(4\pi)\). At a common
node y the two x-slice maxima satisfy \[
 A_i=\sup_x|h_i(x,y)|\ge a r^2,\qquad a=1/(64\pi^2).
\] Choose a common grid abscissa q with \(|h_i(q,y)|\ge B A_i\). Write
\(K=aB\). At this point the normalized cross product is bounded by
\(50c r^3/K^2\), so the absolute normalized dot product exceeds 0.9 for
small c.

We claim D is negative there. Otherwise use (3) on this row with
\(p=x_0\). Both zeros lie outside the square, so \(u_j\ge r/\pi\). By
(1) measured from the antipode and (2), \[
 |h_i(z_j,y)|\le100 c r^3(\pi u_j+r/2)\le500 c r^3 u_j .
\] Here and below a circle argument in a field evaluation denotes the
varying coordinate. The slice derivative estimate gives
\(v_j\ge B/(4\pi)=:b_0\) since the zero values are at most \(BA_i/2\)
for small c. If the shorter arc contains \(p\), then
\(w\ge2(u_1+u_2)/\pi\ge4r/\pi^2\). If it contains \(q\), then
\(w\ge2(v_1+v_2)/\pi\ge4b_0/\pi\). Both give \(w\ge b_0r\).
Dividing (3) by the size of its leading
term gives \[
 \frac{|e_i|}{|L_q(p)|\,|h_i(q,y)|}
 \le \frac{500 c r^3(v_1+v_2)}{w K r^2}
 \le \frac{1000 c}{b_0 K}.
\] Make this less than 0.1. The leading vectors have normalized dot
product above 0.9, and errors of relative size 0.1 can change their dot
product by at most 0.21 times the product of their original lengths.
This contradicts negativity at p.~Thus the grid column contains a
negative point with both lengths at least \(K r^2\).

\subsection{Second circle --- from that column to the
grid}\label{second-circle-from-that-column-to-the-grid}

Use p for this negative point on the column. Let \(M_i\) be the column
maxima. Choose a common grid ordinate q with lengths at least \(B M_i\).
Here the normalized dot product is \(\ge1-2\delta^2>0.9\). Apply (3)
vertically. Now (1)--(2) give only \(|h_i(z_j)|\le50c r^3\), still at
most \(BM_i/2\) for small c, so again \(v_j\ge b_0\).

If the shorter arc contains p then \((u_1+u_2)/w\le\pi/2\). If it
contains q then \(w\ge b_0\) and this ratio is at most \(2/b_0\).
Therefore \[
                 |e_i|\le100 c r^3/b_0^2 < 0.05 K r^2.
\] This time the errors are small relative to the \textbf{actual}
lengths at p.~By the reverse triangle inequality they are less than 0.1
of the leading lengths as well. Positivity follows as before, a
contradiction. This proves the lower bound. For example all smallness
requirements above hold with \(c=10^{-6}K^2 b_0^2\).

The two error estimates have different roles. The first must tolerate a
potentially tiny interpolated value at the antipode. The second uses the
large value already secured on the column.

\section{Upper bound with a gap on the entire
torus}\label{upper-bound-with-a-gap-on-the-entire-torus}

Shift the origin to a cell center in both coordinates. For
\(t=16\gamma\le1/16\) put \[
 f=(1-\cos x)(1-\cos y),\quad m=1-\cos x-\cos y,
 \quad T=t^{3/4}(\sin x,\sin y),
\] \[
 h_0=(T,f+t)/8,\qquad h_1=(T,f+t m)/8.
\] Every frequency is allowed, including the product of cosines. Both
unscaled norms are bounded by \(4+3t+\sqrt2 t^{3/4}<8\). The first
unscaled radius is at least t. For the second, if either absolute sine
is at least \(t^{1/4}/2\), the transverse norm is at least \(t/2\).
Otherwise both absolute cosines exceed \(15/16\). If either cosine is
negative, \(m\ge15/16\). If both are positive, \(m\le-7/8\) and \[
 f\le\sin^2 x\sin^2 y\le t/16 .
\] Thus the second unscaled radius is at least \(t/2\) everywhere.
Division by eight gives the required common lower bound, including the
axes where f vanishes.

The first field lies in the northern hemisphere. The second reaches the
south pole only at the origin among the four transverse zeros. Its
transverse Jacobian there after normalization is \(t^{-1/4}I\), so this
is a regular single preimage. With the south-pole orientation the degree
is \(-1\), giving Chern numbers 0 and 1 in our convention.

At every grid node \(f\ge F_*=(1-\cos(\pi/16))^2>0\). Restrict further
to \(t\le F_*/2\). Both unscaled heights and all intermediate heights
are at least \(F_*/2\). The derivative of \((T,z)/|(T,z)|\) with respect
to z has norm \(|T|/(|T|^2+z^2)\). The heights differ by at most \(2t\).
Hence \[
 \delta\le 4\sqrt2\,t^{7/4}/F_*^2 .
\] The product height vanishes to fourth order along directions through the crossing with both coordinates varying, and vanishes along each axis. It permits transverse
slope of order \(t^{3/4}\). The extra factor t in the observed
difference comes from changing only the height. A gap check confined to
the crossing would miss the other three transverse zeros.

\section{Operational interpretation and
limits}\label{operational-interpretation-and-limits}

For a common record with deterministic operator error at most \(\eta\)
per node, any two compatible models differ by at most \(2\eta\). Thus
\(2\eta<c\gamma^{7/4}\) guarantees a unique Chern number provided a
compatible model exists. Conversely the first model's exact grid itself
is compatible with both examples at the upper-bound error. This works
even when records must be projectors. The exponent is sharp. The
constants are conservative and no efficient fitting algorithm is
claimed.

\section{Relation to prior work}\label{relation-to-prior-work}

Fukui, Hatsugai and Suzuki \cite{FHS} define a gauge-invariant lattice
integer and show its stability under admissible deformations. For the
pair in Section~\ref{upper-bound-with-a-gap-on-the-entire-torus}, the sampled fields tend uniformly to the north pole.
The lattice links can therefore be chosen continuously near those of
constant spinors, with plaquette phases near zero. Both lattice integers
are zero for sufficiently small \(t\), while the continuum degrees
differ. Yu and Gao \cite{YG}, Appendix B, Lemma 6, give a sufficient
mesh size for continuum agreement in terms of a uniform projector
derivative bound. Here the mesh is fixed and the variable is the
precision of the projector measurements.

The construction uses the two-sine vector and cosine mass skeleton
of Qi, Wu and Zhang \cite{QWZ} up to a spin-plane rotation. The product
height and the different scales of the transverse and vertical terms
produce the claimed separation. Sticlet et al. \cite{SPFKS} give a
finite regular-value formula for the continuum degree from a Hamiltonian
model. The proof here uses a regular value to verify the degree of the
explicit pair. Its lower bound compares all admissible models using
only their finite projector records.

Quench tomography \cite{HLE} and momentum-resolved Berry curvature
reconstruction \cite{Flaeschner} motivate the state data. The uniform
radius bound and exact Fourier support are independent model
assumptions. The precision threshold is deterministic and concerns
identifiability. It leaves algorithmic cost and experimental error
budgets open.

\section*{Declarations}
\textbf{Funding.} None.\par
\textbf{Conflicts of interest.} None.\par
\textbf{Data availability.} The results are analytic. No datasets or
external computational inputs were used.\par
\textbf{AI disclosure.} The author directed the research through conversations with an AI assistant. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author checked and understood some, but not all, parts of the work.

\end{document}